\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1.03in]{geometry}
\usepackage{mathtools,amssymb,microtype}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\coker}{coker}
\title[Fr\"oberg's conjecture in four variables]{Fr\"oberg's conjecture in four variables}
\author{Vlado Vojdanovski}
\date{}
\hypersetup{pdftitle={Fröberg's conjecture in four variables},pdfauthor={Vlado Vojdanovski}}
\begin{document}
\begin{abstract}
We prove Fr\"oberg's conjecture for general homogeneous forms of arbitrary
prescribed degrees in four variables over a field of characteristic zero.
Using Anick's theorem, we reduce the problem to two consecutive degrees.
We compute the required ranks by deforming special systems of equations.
In one construction the equations vanish on the zero scheme of a section of
a rank-three bundle on $\mathbf P^3$. In the other, several equations have
a common linear factor. We control the first variation by evaluating
relations on the finite scheme in the first case and restricting them
to a plane in the second.
\end{abstract}
\maketitle
\section{Introduction}

Fix a polynomial ring $S=k[x_0,x_1,x_2,x_3]$ with its standard grading. What is the Hilbert series of the quotient by $r$ general forms of degrees $d_1,\ldots,d_r$? For at most four forms the answer follows from the Koszul resolution of a complete intersection. For larger $r$ the same alternating sum of free modules still gives a candidate for the Hilbert function, but its coefficients can become negative. Fr\"oberg conjectured that the Hilbert function follows these coefficients up to the first nonpositive one, at which point the quotient vanishes \cite{Froberg}.

For a series $P(z)=\sum_{v\ge0}F(v)z^v$ with $F(0)>0$, let $[P(z)]_+$ denote the sum of the terms strictly before its first nonpositive coefficient. If every coefficient is positive, set $[P]_+=P$.

\begin{theorem}\label{thm:main}
Let $k$ be a field of characteristic zero and let $d_1,\ldots,d_r$ be positive integers. For a general tuple $(f_1,\ldots,f_r)\in\prod_i S_{d_i}$,
\[
 \Hilb_{S/(f_1,\ldots,f_r)}(z)
 =\left[\frac{\prod_{i=1}^r(1-z^{d_i})}{(1-z)^4}\right]_+ .
\]
\end{theorem}

Anick proved the conjecture in three variables~\cite{Anick}.
In four variables the case of five equations follows from the
Stanley--Watanabe strong Lefschetz theorem~\cite{Stanley,Watanabe}.
Trung treated six equations under restrictions on their successive
degrees~\cite[Theorem~4.6]{Trung}.
For forms of a common degree $d$, work of Fr\"oberg and Hollman,
Nicklasson, and Wang covers all numbers of generators for $d\le9$
\cite{FH,Nicklasson,Wang}. Wang also treats six forms for $d\le30$
\cite[Theorem~A]{Wang}. Fr\"oberg and Oneto proved the formula for
eight forms of every common degree~\cite[Corollary~1.24]{Oneto}.
In a different direction, Boij, Dannetun and Lundqvist proved the
formula through degree $2d-1$ for fixed $d$ and sufficiently many
variables~\cite[Theorem~2]{BDL}.

A relation among the forms which is not generated by Koszul relations
can increase the Hilbert function above the predicted value. A general plane
section lets us follow such a relation from one degree to the next.
More precisely, until the quotient first vanishes, multiplication by
a general linear form is injective on first Koszul homology and
higher Koszul homology vanishes. Consequently we need only determine
the Hilbert function immediately before and at the first predicted
zero (Proposition~\ref{crit:two}).

We argue by induction on the sum of the degrees. The central question
is how to deform a special tuple so as to remove its excess relations.
If $(a_i)$ is a relation and we vary $f_i$ by $u_i$, its first
variation is the class of $\sum_i a_i u_i$ in the special quotient.
In both constructions we find a space on which this map becomes a
multiplication pairing.

In Section~\ref{bundle:section} we use the construction of
arithmetically Gorenstein point schemes by Migliore and Peterson
\cite{MP}. We choose the twists of a rank-three bundle to fit the
prescribed degrees. Its section may have extra coordinates. We show
how to eliminate them while retaining enough relations to make the
first variation have maximal rank. The key step is to lift relations
among the conormal vectors of the equations on the point scheme.

In Sections~\ref{plane:section}--\ref{surf:pre} we specialize some
of the equations to multiples of a common linear form $H$.
Dividing out $H$ lowers the sum of the degrees, and restricting
the resulting relations to the plane $H=0$ gives the map to be
studied. A single incidence estimate for regular sequences in an
annihilator (Lemma~\ref{lem:regular-incidence}) applies both to a
plane curve and to a complete intersection of points on the plane.

\begin{corollary}
Let $r\ge4$ and let $g_1,\ldots,g_r$ be a general homogeneous complete intersection of degrees $d_1,\ldots,d_r$ in $k[X_1,\ldots,X_r]$. Restricting the equations to a general four-dimensional linear subspace of $k^r$ gives the Hilbert series in Theorem~\ref{thm:main}.
\end{corollary}
\begin{proof}
For a fixed four-dimensional subspace, restriction is surjective on the space of forms of each degree. The inverse image of the open set of Theorem~\ref{thm:main} therefore meets the dense open set of regular sequences. Varying the subspace gives the assertion for a general pair.
\end{proof}

A general tuple means one in a nonempty Zariski open subset of its coefficient space. We may compute ranks over its rational function field. Enlarging the ground field to exhibit a specialization of a given rank is harmless, since that rank is detected by a nonzero minor in the original coefficient variables. For the arguments about finite schemes we will distinguish the generic fibre over the coefficient field from its base change to an algebraic closure.

\section{Reduction to two degrees}\label{crit:section}

Let $f_1,\ldots,f_r$ be general forms of positive degrees
$d_1,\ldots,d_r$ in $S=k[x_0,x_1,x_2,x_3]$. Put $A=S/(f_1,\ldots,f_r)$ and write
\[
 F(v)=[z^v]\,\frac{\prod_i(1-z^{d_i})}{(1-z)^4},
 \qquad T=\min\{v:F(v)\le0\}.
\]
We take Hilbert functions to be zero in negative degrees. For $r\ge4$
the signed series is a polynomial and $A$ is Artinian. In particular,
both $T$ and $E=\min\{v:A_v=0\}$ are finite.

\begin{proposition}\label{crit:two}
For $r\ge4$, it suffices to prove
\[
 \dim A_{T-1}\le F(T-1),\qquad A_T=0.
\]
\end{proposition}

\begin{proof}
Choose a general
linear form $H$, put $R=S/(H)$ and let
$D_i=R/(\bar f_1,\ldots,\bar f_i)$. Write $b_i$ for the first
zero of its Hilbert function, allowing $b_i=\infty$. Let $\bar K_i$ be the Koszul
complex of the first $i$ restricted forms. These forms are jointly
general in $R$. By Anick's theorem~\cite{Anick}, the Hilbert series
of $D_i$ agrees with the untruncated product in all degrees below
$b_i$. Diem's criterion for regularity up to a given degree
\cite[Theorem~1]{Diem} then gives
\[
 H_1(\bar K_i)_v=0\qquad(v<b_i).
\]

For each $i$ with $b_{i-1}<\infty$, specialize the first $i-1$
forms to general forms in three variables and the $i$th to $H^{d_i}$,
where $H$ is the fourth variable. The resulting quotient by the
first $i$ forms is $D_{i-1}\otimes_k k[H]/(H^{d_i})$, which is
zero in degree $b_{i-1}+d_i-1$. Surjectivity of the corresponding
degree map is open, so $E<b_{i-1}+d_i$. This inequality also holds
when $b_{i-1}=\infty$. For $v\le E$ the exact sequence for adjoining $\bar f_i$
contains
\[
 H_j(\bar K_{i-1})_v\longrightarrow H_j(\bar K_i)_v
 \longrightarrow H_{j-1}(\bar K_{i-1})_{v-d_i}.
\]
The last term vanishes for $j=2$ by the strict inequality just proved.
Induction on $i$ now gives $H_j(\bar K_i)_v=0$ for all $j\ge2$
and $v\le E$.

Let $K_\bullet$ be the Koszul complex of the full list over $S$.
Multiplication by $H$ on its free terms gives an exact sequence of
complexes with quotient $\bar K_r$. The homology sequence makes
$H_q(K_\bullet)_{v-1}\to H_q(K_\bullet)_v$ surjective for
$q\ge2$ and $v\le E$, and makes the same map injective for $q=1$.
Starting in negative degree gives $H_q(K_\bullet)_v=0$ for
$q\ge2$ throughout this range. The Euler characteristic is therefore
\[
 \dim A_v=F(v)+\dim H_1(K_\bullet)_v\qquad (0\le v\le E).
\]
In particular $F(E)\le0$, hence $T\le E$. If $A_T=0$, then $T=E$.
The assumed upper bound in degree $T-1$ now gives
$H_1(K_\bullet)_{T-1}=0$, and injectivity propagates this
vanishing to every earlier degree. These are precisely the
coefficients retained by the positive truncation.
\end{proof}

\begin{lemma}\label{crit:discard}
Suppose that the asserted Hilbert series holds for lists of smaller
total degree. At either test degree $t=T-1,T$, one may assume every
$d_i<t$.
\end{lemma}

\begin{proof}
If some $d_i\ge t$, retain just the forms of degree less than $t$
and let $G(v)$ be their signed coefficient. The two series agree
through $t-1$, where all the coefficients are positive. Hence the
inductive formula gives $\max\{G(t),0\}$ for the dimension of the
retained quotient in degree $t$, even if its first nonpositive
coefficient occurs at $t$. Generators of degree greater than $t$
do not affect this space. The $s$ generators of degree exactly $t$
give $s$ independently general vectors in it, since the projection
from $S_t$ is surjective. The resulting dimension is
$\max\{G(t)-s,0\}=\max\{F(t),0\}$, as required.
\end{proof}

\subsection*{First variations}
We use the following two elementary observations in both deformation
arguments. For a pencil $M_0+\varepsilon M_1$ write $\overline M_1$
for the map $\ker M_0\to\coker M_0$ induced by $M_1$.

\begin{lemma}\label{lem:variation}
Over the rational function field in $\varepsilon$,
\[
 \rank(M_0+\varepsilon M_1)\ge\rank M_0+\rank\overline M_1 .
\]
\end{lemma}
\begin{proof}
Choose bases in which the only nonzero block of $M_0$ is an identity
matrix. Adjoin to it the rows and columns of a nonzero maximal minor
of the complementary block of $M_1$. The first nonzero coefficient
of the resulting determinant is that minor.
\end{proof}

\begin{lemma}\label{lem:generic-kernel}
Let $M(U)=\sum_j U_j M_j$ be a linear family of maps between two fixed finite-dimensional spaces over $F$, with $U_j$ independent indeterminates. Over $F(U)$,
\[
   \lambda(M_j x)=0\qquad
   (x\in\ker M(U),\quad \lambda\in(\coker M(U))^*,\quad\text{all }j).
\]
\end{lemma}
\begin{proof}
Differentiate $M(U)x(U)=0$ with respect to $U_j$. Applying $\lambda$ kills the term $M(U)\,\partial x/\partial U_j$.
\end{proof}

\section{Reduction by the degrees of the first six forms}
\label{mid:section}

Assume the theorem for smaller sums of degrees. A linear equation
reduces the problem to Anick's theorem. At most four general equations
form a regular sequence. For five equations we use the classical
case of one more generator than variables~\cite[Example~2]{Froberg}.
We will also use that a general complete intersection of four forms
has the strong Lefschetz property. This follows by openness from the
Stanley--Watanabe theorem for monomial complete intersections
\cite{Stanley,Watanabe}. Thus a general linear form $L$ acts by
maps of maximal rank between any two graded pieces via the
corresponding power of $L$.

Apply Lemma~\ref{crit:discard} and fix one of the two degrees $t=T-1,T$. Thus $r\ge6$ and
$2\le d_1\le\cdots\le d_r<t$. Write $S_j=d_1+\cdots+d_j$ and set
$a=d_1$, $b=d_2$. At these two degrees it suffices to exhibit a specialization
whose quotient has dimension at most $\max\{F(t),0\}$.

\begin{lemma}\label{mid:three-points}
If $t\ge S_3-3$, the general tuple has the predicted Hilbert function in
the tested degree.
\end{lemma}
\begin{proof}
The first three general equations cut out a reduced set $D$ of
$N=d_1d_2d_3$ points in $\mathbf P^3$. Dehomogenize with a linear form
nonvanishing at every point. Over an algebraic closure $\bar k$, write $E_v\subset\bar k^D$ for the evaluation
space in degree $v$ and $e_v=\dim E_v$. Its first differences are the
coefficients of $\prod_{i=1}^3(1+z+\cdots+z^{d_i-1})$. They are
symmetric and strictly positive in degrees $0,\ldots,s$ for $s=S_3-3$.
In particular $e_t=N$ and $e_d+e_{t-d}>N$ for $0\le d\le t$. For
$t=s$ the excess is the first difference at $d$. For larger $t$ use
monotonicity when $d\le s$, and $e_d=N$ when $d>s$.

Every set of $e_v$ points imposes independent conditions on $E_v$. Indeed,
$D$ is a general hyperplane section of the smooth irreducible curve cut
out by the first two equations, in its embedding by the degree-$d_3$
linear system. By uniform position~\cite{Harris}, in the form of
the sectional monodromy theorem~\cite[Proposition~1.1]{Kadets},
the monodromy group on $D$ is the full symmetric group.
After labelling the points, some $e_v$ coordinate evaluations are
independent by the definition of dimension. Monodromy then gives
independence for every subset of that size for the general section.

For each $i\ge4$ choose a subset $U_i\subset D$ of size $e_{t-d_i}$.
Its complement has at most $e_{d_i}-1$ points. The subspace of $E_{d_i}$
vanishing on this complement contains an element nonzero at every point
of $U_i$, since imposing any one further vanishing condition increases
the rank. Specialize $f_i$ to a lift of such an element. Evaluation of
$E_{t-d_i}$ onto $\bar k^{U_i}$ is surjective. Thus the multiples of $f_i$
in degree $t$ span the whole coordinate subspace supported on $U_i$.
Choose the subsets so that their union has size
$\min\{N,\sum_{i\ge4}e_{t-d_i}\}$. If it covers $D$ the desired upper
bound follows. Otherwise, no pair $i,j\ge4$ satisfies $d_i+d_j\le t$,
since then $e_{t-d_i}+e_{t-d_j}\ge e_{d_j}+e_{t-d_j}>N$.
Consequently $F(t)=N-\sum_{i\ge4}e_{t-d_i}$, which is the dimension
of the specialized quotient.
\end{proof}

\begin{proposition}\label{mid:range}
If $S_6\le3t+4$, the required bound holds outside the range
\begin{equation}\label{mid:point-range}
 \rho=a+b-2,\qquad d_3\ge\rho+1,\qquad t-d_3\le\rho-1 .
\end{equation}
\end{proposition}
\begin{proof}
By Lemma~\ref{mid:three-points} we may take $S_3>t+3$.
Assume the general quotient is nonzero at $t$. Put
\[
 p=\lceil t/2\rceil,\quad n=p+1,\quad
 h=\#\{i:d_i\le p\},\qquad K=\sum_{i=1}^h(n-d_i).
\]
Since $6n>3t+4$, at least one degree is at most $p$.
If $K\ge n$ and $h\le3$, then $h=2$. Indeed one summand is less
than $n$, while for $h=3$ the sum is $3n-S_3<n$.
Thus $a+b\le n$ and $d_3\ge2n-a-b+1$. Using $t\le2n-2$ gives
\eqref{mid:point-range}.

In all other cases the bundle construction of
Proposition~\ref{bundle:midpoint} gives
$H_1(f_1,\ldots,f_r;S)_t=0$. Since $t\le T\le E$, the Euler
identity in the proof of Proposition~\ref{crit:two} gives the bound.
\end{proof}

\begin{lemma}\label{mid:reflection}
Suppose $S_6\ge3t+5$ and $2t>S_4-4$. The induction on degree sum gives
the required bound in degree $t$.
\end{lemma}
\begin{proof}
Fix the first four forms as a general Artinian complete intersection
$B$, with socle degree $\sigma=S_4-4$. Write $b_u=\dim B_u$ and take
$b_u=0$ outside $[0,\sigma]$. If $t>\sigma$, the actual quotient
vanishes. Otherwise put $h=2t-\sigma>0$ and $v=\sigma-t=t-h$.
For a strong Lefschetz linear form $L$, multiplication by $L^h$
identifies $B_v$ with $B_t$. If $d_5\le h$, specialize $f_5=L^{d_5}$.
Every element in the image of $L^h$ belongs to the image of $L^{d_5}$,
so the quotient vanishes.

If $d_5>h$, replace each $d_i$ for $i\ge5$ by $d_i-h>0$.
The inequality $3t<\sigma+d_5+d_6$ gives both $d_5+d_6>t$
and $(d_5-h)+(d_6-h)>v$. Up to the respective targets, neither
product expansion contains a pair of these last equations.
In any such range, the truncated coefficient at $u\le\sigma$ is
\[
  \max\left\{b_u-\sum_i b_{u-e_i},0\right\},
\]
where $e_i$ run over the degrees after the first four. Indeed the
sequence $(b_u)$ is a convolution of interval sequences and is
log-concave with interval support~\cite{Hoggar}. For each $e>0$ the ratio
$b_{u-e}/b_u$ is nondecreasing for $0\le u\le\sigma$.
The first nonpositive coefficient therefore forces all later
coefficients through that range to be nonpositive.

The two target counts coincide since $b_v=b_t$ and
$v-(d_i-h)=t-d_i$. The changed list has smaller degree sum. Choose a
general tuple for it, with the first four forms in the Lefschetz open,
and denote the remaining forms by $g_i$. Specialize the original
remaining forms to $L^h g_i$. The isomorphism $B_v\to B_t$
identifies the sums of the multiplication images in the two degrees,
so the specialized original quotient has the dimension just computed.
\end{proof}

We are left with the degrees in \eqref{mid:point-range} and with
\[
          2d_1-2\le t,\qquad 2t\le S_4-4 .
\]
Here the lower bound on $t$ uses Proposition~\ref{prop:initial}.
Sections~\ref{plane:section}--\ref{surf:pre} treat both ranges by
restriction to a plane. We first prove the assertion about first
homology used in Proposition~\ref{mid:range}.

\section{Rank-three bundles and first Koszul homology}
\label{bundle:section}

Keep the induction hypothesis of Section~\ref{mid:section}. Recall that
\[
 p=\lceil t/2\rceil,\quad q=t-p,\quad n=p+1,\quad
 h=\#\{i:d_i\le p\},\qquad K=\sum_{i=1}^h(n-d_i).
\]

\begin{proposition}\label{bundle:midpoint}
Suppose $S_6\le3t+4$ and $S_3>t+3$. Assume further that
either $K<n$ or $h\ge4$.
If the general quotient is nonzero in degree $t$, then
$H_1(f_1,\ldots,f_r;S)_t=0$ for a general tuple.
\end{proposition}

The aim is to specialize the equations so that their degree-$t$
quotient is the algebra of functions on a finite scheme $Z$ and
evaluation on $Z$ detects every relation modulo Koszul boundaries.
A perturbation then pairs the values of the relations with those
of the perturbing forms. The choice of $Z$ will make this pairing
a map of maximal rank.

We use the zero scheme of a section of a rank-three kernel bundle
as in Migliore and Peterson~\cite[Theorem~3.1]{MP}. Put
$\theta=2n$ and $\tau=\theta-4$, so $t=\tau+1$ or $\tau+2$.
The determinant $\mathcal O(\theta)$ is chosen so that the
complementary degrees in the evaluation pairing add to $\tau$.

\subsection*{Choice of the twists}
Append $c=\max\{0,n-K\}$ copies of $p$ to $d_1,\ldots,d_h$,
and call the resulting degrees $e_1,\ldots,e_{h+c}$. These extra
entries will be eliminated when we return to the prescribed equations.
We will realize these forms as the coordinates of a section of
the kernel of a map $\bigoplus_i\mathcal O(e_i)\to
\bigoplus_j\mathcal O(s_j)$. The rank condition requires
$b=h+c-3$ rows. The three conditions below ensure respectively
that the map is surjective, that its kernel has the desired
determinant, and that evaluation detects relations in degree $t$.

\begin{lemma}\label{bundle:twists}
Under the hypotheses of Proposition~\ref{bundle:midpoint}, including
nonvanishing of the quotient, $b\ge0$ and there are integers
$s_1,\ldots,s_b$ satisfying
\begin{equation}\label{bundle:shifts}
 e_{j+3}\le s_j\le n,\qquad
 \sum_i e_i-\sum_j s_j=\theta,\qquad
 s_i-s_j\le\theta-t-1\quad(1\le i,j\le b).
\end{equation}
When $c>0$ we may take every $s_j=n$.
\end{lemma}
\begin{proof}
The bound on $S_6$ gives $h\ge1$. If $c>0$ and $h=1$, then
$c=d_1\ge2$, so $b\ge0$ in all cases with $c>0$. Taking every
$s_j=n$ works because $\sum_i(n-e_i)=K+c=n$.

Suppose $c=0$, so $h\ge4$. Starting with $h-3$ copies of $n$, we
must decrease their sum by $\Delta=K-n=(h-1)n-S_h$.
The allowed decreases $n-d_{j+3}$ are positive and sum to
$\Delta+S_3-\theta>\Delta$. For $h=4$ there is just one row.
For $h\ge5$, nonvanishing in degree $t$ for the first five forms
implies
\begin{equation}\label{bundle:five}
 S_5\ge 2t+5.
\end{equation}
Indeed, if $b_v$ is the Hilbert function of the first four forms,
the five-generator formula gives $b_t>b_{t-d_5}$. Symmetry and
unimodality about $(S_4-4)/2$ imply $2t<S_4-4+d_5$.
For $h=5$ this gives $\Delta\le1$.

Let $h\ge6$, $L=(t+1)/2$, $a_i=L-d_i$ for $i\le h$, and
$A_m=\sum_{i\le m}a_i$. The $a_i$ are nonnegative and nonincreasing.
We claim that $A_h<L$. Otherwise take $m$ least with $A_m\ge L$.
By \eqref{bundle:five}, $A_5\le L-3$, so $m\ge6$ and
$a_1+a_m\le L-3$. Hence
\[
 \sum_{i\le m} a_i^2\le a_1 A_m<a_1(L+a_m)<L^2,
 \qquad \sum_{i\le m}a_i^3<L^3 .
\]
Write $F_m$ for the signed coefficient of the first $m$ forms.
As $S_3>t+3$, only the constant, single and pair terms of the
numerator contribute at $t-1$. With $P(x)=x^3-x$ we get
\[
 6F_m(t-1)=P(2L)-\sum_{i\le m}P(L+a_i)
                 +\sum_{i<j\le m}P(a_i+a_j).
\]
This uses $6\binom{x+1}{3}=P(x)$ also at $x=0,1$.
Collecting terms gives
\[
\begin{aligned}
 6F_m(t-1)={}&(5-m)\Bigl(L^3-\sum_{i\le m}a_i^3\Bigr)\\
 &-(A_m-L)\Bigl(3\Bigl(L^2-\sum_{i\le m}a_i^2\Bigr)+m-2\Bigr)<0 .
\end{aligned}
\]
For $m<r$ this contradicts induction, since the quotient by the first
$m$ forms surjects onto the nonzero degree-$t$ quotient. For $m=r$
it contradicts $t\le T$. Thus $A_h<L$.

Now $\Delta=A_h-L+(h-1)(n-L)$. For even $t$ this gives
$\Delta\le\lfloor(h-2)/2\rfloor$, so we can decrease each shift
by at most one. For odd $t$ we have $\Delta\le h-2$, so after one
decrease per row at most one more is needed, and a row allowing it
exists by the bound on the sum of the allowed decreases. The spread
is at most one for even $t$ and two for odd $t$, as required.
\end{proof}

\subsection*{The section and its relations}
On $\mathbf P^3$ take a general map
\[
 A:\mathcal G=\bigoplus_{i=1}^{h+c}\mathcal O(e_i)
       \longrightarrow\mathcal H=\bigoplus_{j=1}^{b}\mathcal O(s_j),
 \qquad \mathcal E=\ker A .
\]
Entries of negative degree are zero. At any fixed point a left
nullvector with last nonzero entry in position $j$ imposes at least
$j+3$ independent conditions on $A$, one from each of its first
$j+3$ columns, by \eqref{bundle:shifts}. The vector has $j-1$
projective parameters. Thus failure of surjectivity has codimension
at least four at a fixed point, and a general map is everywhere
surjective. Consequently $\mathcal E$ has rank three and determinant
$\mathcal O(\theta)$. The quotient $\mathcal E^*(p)$ of
$\mathcal G^*(p)$ is globally generated, and so is
$\bigwedge^2(\mathcal E^*(p))\simeq\mathcal E(-2)$.
In particular $\mathcal E$ is globally generated.

Over the field of the generic matrix choose a general section
\[
 f=(f_1,\ldots,f_h,g_1,\ldots,g_c)\in H^0(\mathcal E).
\]
Let $Z$ be its zero scheme, $J$ the ideal generated by these
coordinates and $Q=J^{\mathrm{sat}}$. The incidence of a section
and one of its zeros is a vector bundle over $\mathbf P^3$ of
dimension $h^0(\mathcal E)$. It is integral, so the generic fibre
over the section space is either empty or the spectrum of a finite
field extension $D$ of the coefficient field. This extension is
separable in characteristic zero.

\begin{lemma}\label{bundle:full}
The scheme $Z$ is nonempty, $Q_t=J_t$, and $H^0(A)$ is surjective.
If $b>0$ then $Q_v=J_v$ for $v<\theta-\max_j s_j$, and if $b=0$
then $Q=J$. Every homogeneous relation on the coordinates of $f$
is, modulo Koszul boundaries, of the form $A^{\mathsf T}u$.
In degree $t$ a relation whose coefficients vanish on $Z$ is a
Koszul boundary.
\end{lemma}
\begin{proof}
The dual of the defining sequence and the resolution of its
second exterior power are
\[
\begin{gathered}
 0\to\mathcal H^*\to\mathcal G^*\to\mathcal E^*\to0,\\
 0\to\Sym^2\mathcal H^*\to\mathcal H^*\otimes\mathcal G^*
    \to\bigwedge^2\mathcal G^*\to\bigwedge^2\mathcal E^*\to0 .
\end{gathered}
\]
Line bundles on $\mathbf P^3$ have no intermediate cohomology.
Thus both rightmost quotient maps are surjective on global sections
in every twist. Also
\begin{equation}\label{bundle:van}
 H^1((\bigwedge^2\mathcal E^*)(v))
   = H^1(\mathcal E(v-\theta))=0 \qquad (v\ge\theta-3),
\end{equation}
since $H^3((\Sym^2\mathcal H^*)(v))=0$ for $v\ge\theta-3$
by $s_i+s_j\le\theta$. Taking $v=\theta$ gives surjectivity of $H^0(A)$.

The section is regular if it has zeros, and its Koszul complex
is exact also in the empty case. Put
$\mathcal R=\ker(\mathcal E^*\to\mathcal I_Z)$. The two sequences
\[
 0\to\mathcal O(-\theta)\to\bigwedge^2\mathcal E^*
     \to\mathcal R\to0,\qquad
 0\to\mathcal R\to\mathcal E^*\to\mathcal I_Z\to0
\]
give, using $H^1(\mathcal E^*(v))=0$,
\[
 (Q/J)_v\simeq H^1(\mathcal R(v))
    \simeq H^1(\mathcal E(v-\theta)).
\]
Here the image of $H^0(\mathcal E^*(v))$ in $Q_v$ is $J_v$
by the surjection from $H^0(\mathcal G^*(v))$.
This is the saturation calculation of \cite[\S3]{MP}.
The last group vanishes at $v=t$ by \eqref{bundle:van}, and whenever
$H^0(\mathcal H(v-\theta))=0$. This gives the asserted equalities.
In particular $Q_0=J_0=0$, so $Z$ is nonempty.

A relation of degree $v$ maps to a section of $\mathcal R(v)$.
It lifts to $(\bigwedge^2\mathcal E^*)(v)$ and then to
$(\bigwedge^2\mathcal G^*)(v)$ on global sections. Subtracting the
corresponding Koszul boundary leaves $A^{\mathsf T}u$, with
$u_j\in S_{v-s_j}$. If $v=t$ and all coefficients vanish on $Z$,
then each $u_j$ vanishes there by fibrewise injectivity of
$A^{\mathsf T}$. By \eqref{bundle:shifts},
$t-s_j<\theta-\max_i s_i$, so $u_j\in J$.
Each row of $A$ is a relation, and $J$ annihilates Koszul homology.
This proves the last assertion.
\end{proof}

\subsection*{Return to the prescribed degrees}
Keep $f_1,\ldots,f_h$ and set
\[
 F_i=f_i\quad(i\le h),\qquad
 F_i=\sum_{a=1}^c B_{ai}g_a\quad(i>h),\qquad I=(F_1,\ldots,F_r),
\]
where the $B_{ai}$ are independently general of degree $d_i-p$.
When $c=0$ we specialize the last $r-h$ equations to zero.
The algebra $D$ remains a field after adjoining the coefficients
of $B$, a purely transcendental extension.

For example, take $(d_i)=(3,3,4,4,4,4)$ and $t=6$. Here $p=3$,
$h=c=2$ and $b=1$. The section consists of four cubics
$f_1,f_2,g_1,g_2$ satisfying one linear relation. We keep
$f_1,f_2$ and take four quartics of the form $L_i g_1+M_i g_2$ with
$L_i,M_i$ general linear forms. Modulo the six prescribed equations
the original relation supplies a fifth column of linear forms in
the two auxiliary generators. The following argument explains why
these five columns suffice in degree three.

\begin{lemma}\label{bundle:actual}
We have $I_t=Q_t$. Evaluation of coefficients on $Z$ is injective
on $H_1(F_1,\ldots,F_r;S)_t$.
\end{lemma}
\begin{proof}
To prove $I_t=J_t$ we may assume $c>0$. Modulo $I$, the $c$ auxiliary
forms $g_a$ satisfy the relations obtained from $Af=0$ and the
columns of $B$. These give a matrix with $c$ rows, $b$ general
linear columns and $r-h$ further general columns of degrees $d_i-p$.
It suffices that their polynomial multiples span $S_q^c$,
since $q=t-p$.

Select $c+3$ columns, of total degree $R$. If $h\ge6$, take only
linear columns. Then $R-3=c\le q$ since $K\ge h$. If $h<6$,
take the $b$ linear columns and the columns indexed by $h<i\le6$.
Since $b=h+n-K-3$ and $K=hn-S_h$, we obtain
\[
 R=b+\sum_{i=h+1}^6(d_i-p)=S_6-5p-2,
 \qquad R-3\le 3q-2p-1\le q .
\]
Writing $b_i$ for the selected column degrees, the map
$\bigoplus_{i=1}^{c+3}\mathcal O(-b_i)\to\mathcal O^c$
is surjective everywhere by the same codimension-four count as
above. Its kernel $\mathcal V$ has rank three and determinant
$\mathcal O(-R)$. Applying the exterior-power sequence used in
\eqref{bundle:van} to
$\mathcal V(q)\simeq(\bigwedge^2\mathcal V^*)(q-R)$ gives
$H^1(\mathcal V(q))=0$, since $H^3(\mathcal O(q-R))=0$.
This proves generation in degree $q$, and hence $I_t=J_t=Q_t$.

Boundaries evaluate to zero. Conversely, suppose the coefficients
of a degree-$t$ relation on $F$ vanish on $Z$. For $i>h$ the
coefficient has degree $t-d_i<p$, so by Lemma~\ref{bundle:full}
it belongs to $J$ and hence to $(f_1,\ldots,f_h)$.
Subtract boundaries with the first $h$ equations to remove these
coefficients. Extend the remaining relation by zeros in the auxiliary
positions. By Lemma~\ref{bundle:full} it is the boundary of a
two-chain $w$ on $f$.

If $c>0$, contract $w$ with the dual basis vector of an auxiliary
position $a$. Contraction anticommutes with the Koszul differential
$\partial$, so $\iota_a w$ is a cycle of degree $q$. Since
$q\le p$ and every row has degree $n=p+1$, Lemma~\ref{bundle:full} gives
$\iota_a w=\partial v_a$. The two-chain $v_a$ uses only the first
$h$ positions, because $q<p+d_1$. Adding
$\partial(\mathbf e_a\wedge v_a)$ to $w$ makes this contraction
zero and leaves the other auxiliary contractions unchanged.
Repeating for every $a$ produces a boundary using only the first
$h$ generators, as desired.
\end{proof}

\subsection*{Lifting conormal relations}
Choose a linear form $L$ nonvanishing on $Z$. Divide the restriction
of a form of degree $v$ by $L^v$ and denote the resulting image of
$S_v$ in $D$ by $C_v$, with $C_v=0$ for $v<0$.
The spaces $C_v$ are nested, $1\in C_1$, and $C_1$ generates $D$
as an algebra.

By the theorem of Migliore and Peterson~\cite[Theorem~3.1 and
(3.1)]{MP}, $S/Q$ is Gorenstein with last free module $S(-\theta)$
in its resolution. Indeed, the maximal minors of $A$ have no
projective common zero. If they generate the unit ideal, a constant
maximal minor splits off the target and the kernel is a sum of
three line bundles. This gives the same conclusion by the
complete-intersection resolution, also when $b=0$.
Thus the Artinian reduction by $L$ has socle degree $\theta-3=\tau+1$.
Its Hilbert function consists of the first differences of $\dim C_v$.
Symmetry gives
\[
 \dim D-\dim C_v=\dim C_{\tau-v}.
\]
In particular $C_t=D$ and $C_\tau$ is a hyperplane.
Fix a nonzero functional $\eta$ vanishing on $C_\tau$. As $D$ is
a field, $(u,v)\mapsto\eta(uv)$ is a perfect pairing. Products and
the dimension identity give $C_v^\perp=C_{\tau-v}$.

Let $U\subset D^r$ be the image of the degree-$t$ relations on $F$
under evaluation. Let $H_Z\subset D^r$ be the kernel of the map
sending each basis vector to the class of $F_i$ in the conormal
space $(\mathcal I_Z/\mathcal I_Z^2)|_Z$, using $L$ to trivialize
the twists. We claim that
\begin{equation}\label{bundle:lift}
 C_1\Bigl(H_Z\cap\prod_{i=1}^r C_{d_i}^\perp\Bigr)
       \ \subseteq\ U\ \subseteq\ H_Z .
\end{equation}
The second inclusion follows by reducing a relation modulo
$\mathcal I_Z^2$. For the first, take $y$ in the intersection.
In the coordinates of the section $f$ it gives a conormal relation
\[
 x=\bigl((y_i)_{i\le h},\,B(y_i)_{i>h}\bigr),\qquad
 x_i\in C_{\tau-e_i}.
\]
Here $B$ is evaluated on $Z$ and each product $B_{ai}y_i$ lies in
$C_{\tau-p}$. Regularity of the section identifies
$\mathcal E^*|_Z$ with the conormal bundle. Thus
$x=A^{\mathsf T}u$ on $Z$. For every section $v$ of $\mathcal G$,
\[
 \eta\bigl(u\cdot Av\bigr)=\eta(x\cdot v)=0 .
\]
Since $H^0(A)$ is onto by Lemma~\ref{bundle:full}, we get
$u_j\in C_{s_j}^\perp=C_{\tau-s_j}$.

Lift the $u_j$ and the $y_i$ for $i>h$ to forms of the indicated
degrees. The rows of $A$ give a degree-$\tau$ relation
$A^{\mathsf T}u$ on $f$. Its auxiliary coefficients differ from
$B(y_i)_{i>h}$ by forms vanishing on $Z$ of degree $\tau-p=p-2$.
By Lemma~\ref{bundle:full} these differences are in $(f_1,\ldots,f_h)$.
Subtracting Koszul boundaries involving an auxiliary and a retained
form makes the auxiliary coefficients exactly $B(y_i)_{i>h}$ without
changing any values on $Z$. Substitution now gives a relation on
$F$ of degree $\tau$ evaluating to $y$. Multiplying by any linear
form and by $L^{t-\tau-1}$ proves \eqref{bundle:lift}.

\begin{proof}[Proof of Proposition~\ref{bundle:midpoint}]
Perturb each $F_i$ independently by a general form of degree $d_i$.
By Lemma~\ref{bundle:actual}, evaluation identifies first homology
with $U$ and the degree-$t$ quotient with $C_t=D$.
The first variation kills Koszul boundaries and induces
\[
 \Psi:U\longrightarrow D,\qquad
 y\longmapsto\sum_i u_i y_i,\qquad u_i\in C_{d_i}
\]
with the $u_i$ independently general. The algebra $D$ remains a field over the rational function field in these parameters.

Suppose $W=\ker\Psi$ is nonzero and the image is proper. Choose
$0\ne\beta\in(\operatorname{im}\Psi)^\perp$.
Lemma~\ref{lem:generic-kernel} applied to the functional
$z\mapsto\eta(\beta z)$ gives $\beta W_i\subseteq C_{d_i}^\perp$
for every coordinate projection $W_i$ of $W$. As $H_Z$ is a
$D$-vector space, \eqref{bundle:lift} gives $C_1\beta W\subseteq U$.
The defining equation for $W$ then gives $C_1\beta W\subseteq W$.
Since $1\in C_1$ and $\beta$ is a unit, $\beta W=W$ by dimension.
Thus $W$ is stable under $C_1$, hence under all of $D$. Any nonzero
$W_i$ must equal $D$, contradicting $\beta W_i\subseteq C_{d_i}^\perp$.
This proves maximal rank.

Surjectivity would force the general quotient to vanish by
Lemma~\ref{lem:variation}. Hence $\Psi$ is injective.
The same lemma bounds the dimension of the general relation space
by the dimension of the specialized boundary space. The rank of the
boundary map can only increase under general deformation, so all
general relations in degree $t$ are Koszul boundaries.
\end{proof}

\section{Deformation along a plane section}\label{plane:section}

Let \(C\) be the quotient of the four-variable polynomial ring by one or
two general forms. Choose a general linear form \(H\), which is a
nonzerodivisor on \(C\), and put \(P=C/HC\). Write
\[
 B(v)=\dim C_v,\qquad p(v)=\dim P_v=B(v)-B(v-1),
\]
taking all graded pieces of negative degree to be zero. Reindex the
remaining equations by \(i=1,\ldots,s\), in nondecreasing order of their
degrees \(d_i\). At the degree \(t\) under consideration put
\[
 y_i=t-d_i,\qquad V=B(t)-\sum_{i=1}^{s}B(y_i).
\]
We assume \(2\le d_i<t\) and \(d_i+d_j>t\) for \(i\ne j\). Thus \(V\) is
the coefficient of degree \(t\) in the proposed series before truncation.

We use the following observation throughout the section. The Hilbert
functions \(B\) and \(p\) are log-concave. Indeed, their generating
functions are products of factors \(1+z+\cdots+z^{e-1}\) and
\((1-z)^{-1}\), and convolution preserves log-concavity for nonnegative
sequences whose supports are intervals. Hence, for either function
\(b\) and any shift \(d\), the ratio \(b(v-d)/b(v)\) is nondecreasing
as \(v\) increases. In the absence of pair terms through degree \(v\),
the truncated coefficient is therefore the positive part of
\(b(v)-\sum_i b(v-d_i)\). We write \(w_+=\max(w,0)\).

If \(\sum_i p(y_i)\le p(t)\), Anick's theorem on the plane~\cite{Anick} and the
preceding observation give injectivity of
\(\bigoplus_iP_{v-d_i}\to P_v\) for every \(v\le t\).
A relation in \(C\) restricts to a relation on the plane.
Its coefficients are therefore divisible by \(H\), and division by
\(H\) gives a relation one degree lower. Iteration gives injectivity
in \(C\) and the required quotient dimension \(V\).

Suppose now that \(\sum_i p(y_i)>p(t)\). Take the largest \(m\) for which
\(\sum_{i\le m}p(y_i)<p(t)\). Keep the degrees of these first \(m\) forms
and decrease each remaining degree by one. Put
\[
 z=p(t)-\sum_{i\le m}p(y_i),\qquad
 z'=p(t-1)-\sum_{i\le m}p(y_i-1),\qquad q=y_{m+1}.
\]
Both \(z\) and \(z'\) are positive. If \(F_1,\ldots,F_m\) are the
retained forms, Anick's theorem identifies these two numbers with
the dimensions of \(Z_t\) and \(Z_{t-1}\), where
\(Z=P/(\overline F_1,\ldots,\overline F_m)\). In particular the retained
multiplication map on \(P\) is injective in degrees \(t-1\) and \(t\).

Assume that no two of the modified degrees sum to at most \(t-1\).
Let \(G_i\) be general forms of degree \(d_i-1\) for \(i>m\).
The coefficients of the modified list in degrees \(t-1,t-2\),
before truncation, are respectively
\begin{equation}\label{plane:residual}
 r_1=V-z,\qquad r_2=V+\sum_{i=1}^s p(y_i)-p(t)-z'.
\end{equation}
These identities follow from $B(v)-B(v-1)=p(v)$. Let $R_v$ be
the space of degree-$v$ relations on the modified list
$(F_1,\ldots,F_m,G_{m+1},\ldots,G_s)$ in $C$. By induction, the quotient
dimensions in degrees $t-1$ and $t-2$ are $(r_1)_+$ and $(r_2)_+$.
Rank-nullity gives $\dim R_{t-j}=(-r_j)_+$ for $j=1,2$.

Now specialize the original list to
\[
 I_0=(F_1,\ldots,F_m,HG_{m+1},\ldots,HG_s)\subset C.
\]
Its degree-$t$ relations are precisely the tuples $(Ha_i,b_i)$ with
$(a_i,b_i)\in R_{t-1}$. Indeed, reduction modulo $H$ gives a relation
on the retained forms, whose coefficients vanish by injectivity on the
plane. Dividing by the nonzerodivisor $H$ then recovers the lowered
relation. Hence
\[
 \dim(C/I_0)_t=V+(-r_1)_+=\max\{V,z\}.
\]
If $V\ge z$, this specialization already gives the required upper
bound. If $V<z$, restriction identifies $(C/I_0)_t$ with $Z_t$,
since it is surjective and both spaces have dimension $z$.

Let $X\subset\bigoplus_{i>m}P_{y_i}$ be the image of $R_{t-1}$ under
$(a_i,b_i)\mapsto(\overline b_i)_{i>m}$. When all $\overline b_i$
vanish, the $\overline a_i$ form a relation on the retained forms
in degree $t-1$ and therefore vanish as well. Division by $H$ gives
the exact sequence
\[
 0\longrightarrow R_{t-2}\xrightarrow{\,H\,}R_{t-1}
   \longrightarrow X\longrightarrow 0 .
\]
In particular $\ell:=\dim X=(-r_1)_+-(-r_2)_+$.

Deform each $HG_i$ to $HG_i+\varepsilon U_i$, with $U_i\in C_{d_i}$
independently general. For $V<z$, the derivative of the degree-$t$
multiplication map from its special kernel to its special cokernel is
\begin{equation}\label{plane:variation}
 R_{t-1}\longrightarrow X\xrightarrow{\ \Phi_U\ } Z_t,\qquad
 \Phi_U(x)=\sum_{i>m}\overline U_i x_i .
\end{equation}
Indeed, differentiating the image of the special relation $(Ha_i,b_i)$
gives $\sum_{i>m}U_i b_i$, whose restriction to the plane is the displayed
class. By Lemma~\ref{lem:variation} the general quotient in degree $t$
therefore has dimension at most $z-\rank\Phi_U$.

For $0\ne\lambda\in Z_t^*$, viewed as a functional on $P_t$, set
\[
 \Ann_P(\lambda)_v
   =\{x\in P_v:\lambda(x P_{t-v})=0\},\qquad
 h_v(\lambda)=p(v)-\dim\Ann_P(\lambda)_v\quad(0\le v\le t).
\]
Thus $h_v(\lambda)$ is the rank of the pairing
$P_v\times P_{t-v}\to K$, $(x,w)\mapsto\lambda(xw)$, over the
coefficient field $K$. It is the Hilbert function of the Artinian
Gorenstein algebra $P/\Ann_P(\lambda)$.

For $\Phi_U$ the coefficient directions in each form $U_i$ vary independently. If $x$ lies in its generic kernel and $\lambda$ annihilates its image, Lemma~\ref{lem:generic-kernel} gives
\begin{equation}\label{eq:each-kernel}
       \lambda(e x_i)=0\qquad(e\in P_{d_i},\ i>m).
\end{equation}
This identity also holds after extension of scalars.

\begin{proposition}\label{plane:deformation}
Assume $V<z$ and $r_2\ge V$. If the generic cokernel of $\Phi_U$ is nonzero, let $[\lambda]$ be the generic point of its projectivized dual and put
\[
    D=\sum_{i>m}\bigl(p(y_i)-h_{y_i}(\lambda)\bigr).
\]
When $D>0$, suppose $[\lambda]$ belongs to a constructible locus in $\mathbb P(Z_t^*)$ of codimension at least $D$, defined over the field of the modified list, with constant ranks $h_{y_i}$ for $i>m$.
Then the Hilbert function of the original general quotient in degree
\(t\) is \(V_+\).
\end{proposition}

\begin{proof}
We prove that $\Phi_U$ has maximal rank. This is immediate if it is
surjective. Otherwise, take $[\lambda]$ as in the statement. If $D=0$,
\eqref{eq:each-kernel} implies that $\Phi_U$ is injective. Suppose $D>0$.
For fixed \(\lambda\) let \(K_i\subset P_{y_i}\) be the kernel of its
pairing with \(P_{d_i}\). The possible functionals on \(P_{y_i}\) as
\(U_i\) varies form exactly \(K_i^\perp\), since \(C_{d_i}\to P_{d_i}\)
is onto. Restriction to \(X\) shows that the condition
\(\lambda\Phi_U=0\) imposes
\[
 \ell-\dim\Bigl(X\cap\bigoplus_{i>m}K_i\Bigr)\ \ge\ \ell-D
\]
independent linear conditions on the tuple \(U\).
If $n$ is the dimension of the parameter space, the incidence over the
specified locus has dimension at most
$(z-1-D)+(n-\ell+D)=n+z-1-\ell$. It contains the generic point of
the projectivized dual cokernel over the variation field. Thus
$\dim\coker\Phi_U-1\le z-1-\ell$, which proves maximal
rank. The field of this generic point is purely transcendental over the
field of the modified forms, since it is obtained by adjoining the
coefficients of the variations and projective coordinates in a rational
basis of the dual cokernel.

If $0\le V<z$, the hypothesis $r_2\ge V$ gives $R_{t-2}=0$ and
$\ell=z-V$. Maximal rank in \eqref{plane:variation} therefore gives
quotient dimension at most $V$. If $V<0$, then
$\ell=z-V-(-r_2)_+\ge z$, and the derivative fills the special cokernel.
In both cases rank-nullity for $\bigoplus_i C_{y_i}\to C_t$ gives the
reverse bound $V_+$.
\end{proof}

We will bound the loci in Proposition~\ref{plane:deformation} by
counting regular sequences contained in an annihilator.

\begin{lemma}[Regular sequences in an annihilator]\label{lem:regular-incidence}
Let $P$ be a standard graded Cohen--Macaulay algebra and fix positive
degrees $j_1,\ldots,j_c\le t$. In $\mathbf P(P_t^*)$ consider
functionals with prescribed ranks $h_{j_i}$ whose annihilator contains
a regular sequence of degrees $j_1,\ldots,j_c$. The dimension of this locus is at most
\[
                \sum_{i=1}^c h_{j_i} + \dim Q_t-1,
           \qquad Q=P/(Y_1,\ldots,Y_c),
\]
where the $Y_i$ are any such regular sequence. If $P$ is Gorenstein
and $c=\dim P$, one may replace $\dim Q_t$ by $\dim Q_{\sigma-t}$,
where $\sigma$ is the socle degree of $Q$.
\end{lemma}
\begin{proof}
We may count dimensions over an algebraic closure. Put $p(v)=\dim P_v$.
The ordered projective regular sequences form
an open subset of $\prod_i\mathbf P(P_{j_i})$. Over each sequence,
the projective functionals annihilating it form $\mathbf P(Q_t^*)$,
whose dimension is constant since
$\Hilb_Q(z)=\Hilb_P(z)\prod_i(1-z^{j_i})$.
If $Q_t=0$ the locus is empty. Project the resulting incidence to
the stratum of functionals with the given ranks. The fibre over a
functional in its image is the nonempty open set of regular tuples in
$\prod_i\mathbf P(\Ann_P(\lambda)_{j_i})$, of dimension
$\sum_i (p(j_i)-h_{j_i}-1)$. Subtracting this fibre dimension gives
the bound. The final assertion follows by Artinian Gorenstein duality.
\end{proof}

\section{A plane section of two general equations}\label{points:section}

Fix the first two generators, of degrees \(a\le b\), and put
\(C=S/(f_1,f_2)\) and \(P=C/HC\), where \(H\) is a general linear form.
Write \(B(v)=\dim C_v\), \(p(v)=\dim P_v\), \(N=ab\),
\(\rho=a+b-2\), and \(\tau=\rho-1\).
In this section \(t\ge\rho\), all remaining degrees are strictly below \(t\),
and \(y_i=t-d_i\) for \(i\ge3\). Thus \(y_3\ge y_4\ge\cdots\ge1\).
We use the plane restriction argument with these two fixed generators.

Over the rational function field of the coefficients of the first two forms,
the plane section has coordinate algebra a field \(D\) of degree \(N\).
Indeed we can fix the plane by a change of coordinates. Over each point of
the plane the condition that both forms vanish consists of one linear
equation on each coefficient space. The resulting incidence variety is
integral, and its projection to the coefficient space is generically finite
of degree \(ab\), by transverse intersection. Its generic fibre is
therefore the spectrum of a field. This remains true after adjoining
independent parameters. In particular it holds over the field obtained by
adjoining all remaining coefficients and the coordinates of a general
element of the dual cokernel in a rational basis.

Dehomogenize by a linear form nonvanishing on the finite section. This
identifies the \(P_v\) with nested subspaces of \(D\) and respects products.
The first differences \(e_i=p(i)-p(i-1)\) have generating polynomial
\[
 (1+z+\cdots+z^{a-1})(1+z+\cdots+z^{b-1}).
\]
In particular $P_\rho=D$. Symmetry of the first differences gives
$p(v)+p(\rho-1-v)=N$ for $0\le v<\rho$, and every nonzero
homogeneous element of $P$ over this coefficient field is regular,
since its dehomogenization is a unit in $D$.

\begin{lemma}\label{points:pair}
Suppose \(2t\le a+b+d_3+d_4-4\). If $\sum_{i\ge3}p(y_i)>p(t)$, the maximal initial
segment of remaining generators for which \(\sum p(y_i)<p(t)\) contains
both \(f_3\) and \(f_4\). Let \(q\) be the largest cofactor degree among
the subsequent generators. A general element of the dual cokernel in the
plane restriction argument satisfies \(h_v=p(v)\) for every \(0\le v\le q\).
\end{lemma}
\begin{proof}
Write \(y=y_3\) and \(w=y_4\). The degree hypothesis gives
\(y+w\le\rho-2\). Since \(p\) increases strictly through degree \(\rho\)
and \(p(y)+p(\tau-y)=N\), we have \(p(y)+p(w)<N=p(t)\).
Thus both generators are retained and \(q\le w\). Moreover,
\(d_3=t-y\ge w+2\). The cofactor degree and the generator degree for
each of these two generators are at least \(q\).
Also \(d_3+d_4\ge t+2\), so none of the pair terms enters the tests
before or after lowering degrees.

Suppose a nonzero functional in the generic dual cokernel has its
first contraction kernel in degree $j\le q$. A nonzero element
$Y\in\Ann_P(\lambda)_j$ over its rational coefficient
field is regular by the field property of the point section.
Regularity persists under extension to an algebraic closure, where
we apply Lemma~\ref{lem:regular-incidence}.
The complete intersection $Q=P/(Y)$ has socle degree $\rho+j-1$.
Thus $u=\rho+j-1-t<j$, and $u\ge0$ because $Q_t\ne0$.
In degree $u$ we have $\dim Q_u=p(u)=h_u$ by minimality of $j$.
Since $j\le\min(d_3,y_3)\le t/2$, symmetry and first-half
monotonicity of ternary Gorenstein Hilbert functions
\cite{StanleySI,Zanello} give $h_u\le h_j$. The incidence lemma bounds the
projective dimension of this family by $2h_j-1$.

For fixed $[\lambda]$, annihilation by $f_i$ imposes $h_{y_i}$
linear conditions on its coefficients. For $i=3,4$ we have
$\min(d_i,y_i)\ge j$, so each count is at least $h_j$. These
independently varying forms impose at least $2h_j$ conditions.
The incidence cannot dominate their coefficient space. This excludes
the proposed first kernel.
\end{proof}

\begin{lemma}\label{points:volume}
For \(0\le u\le\rho\) and \(t\ge\rho\) one has
\[
 2B(u)\le(u+2)p(u),\qquad B(t)=N(t+1-\rho/2).
\]
\end{lemma}
\begin{proof}
Regularity of \(H\) gives
\(B(u)=\sum_{i=0}^u(u+1-i)e_i\). The sequence \(e_i\) is symmetric
about \(\rho/2\) and unimodal. For \(i\le u/2\), the index \(u-i\) lies
between \(i\) and \(\rho-i\), so \(e_{u-i}\ge e_i\). Pairing these terms
gives \(\sum_{i=0}^u i e_i\ge (u/2)p(u)\), which is the first inequality.
For \(t\ge\rho\), symmetry gives
\(\sum i e_i=N\rho/2\) and yields the stated equality.
\end{proof}

Write \(I\) for the retained indices, \(z=p(t)-\sum_{i\in I}p(y_i)\),
\(z'=p(t-1)-\sum_{i\in I}p(y_i-1)\), and
\(V=B(t)-\sum_{i\ge3}B(y_i)\). In the case \(V<z\), the numerical
condition in the plane restriction argument is
\[
 \sum_{i\ge3}p(y_i)\ge p(t)+z'.
\]
Under the hypotheses of Lemma~\ref{points:pair}, its left hand side is
strictly greater than
\[
 \frac{2(B(t)-z)}{y+2}\ \ge\ 2N-\frac{2z}{y+2},
\]
using Lemma~\ref{points:volume}, \(y=t-d_3\), and
\(d_3\ge b\ge(a+b)/2\). Maximality of the retained segment gives
\(z\le p(q)\le p(y)\). For \(y\ge2\),
\[
 p(y-1)\ge\frac{y}{y+2}p(y)\ge\frac{2z}{y+2}.
\]
The first inequality is the normalized Hilbert-function inequality
of Boij and Smith~\cite[Theorem~2.1]{BS} in three variables.
Since the generator with cofactor degree \(y\) is retained, this gives
\(z'\le N-2z/(y+2)\). For \(y=1\), both retained forms contribute
\(p(0)=1\) to the preceding degree, and \(z\le p(1)\le3\) gives the same
bound. The numerical condition follows in either case.

It remains to consider \eqref{mid:point-range}. There
\(y=t-d_3\le\rho-1\), and every remaining degree is at least \(\rho+1\).
In particular \(d_3+d_4-t=d_4-y\ge2\), as required for the plane
argument. For each remaining generator, its coefficient
space evaluates onto \(P_{d_i}=D\). Every nonzero \(x\in P_{y_i}\)
over the coefficient field is a unit in \(D\). Thus \(xP_{d_i}=D\),
and no nonzero functional on \(P_t=D\) can annihilate \(xP_{d_i}\).
All these contractions have full rank. When \(V<z\), the same volume inequality now gives
\[
 \sum_{i\ge3}p(y_i)>
 \frac{2(B(t)-z)}{y+2}\ge 2N.
\]
Indeed \(z\le N\) and \(d_3-1-\rho/2\ge1\) give
\(B(t)-z\ge N(y+2)\). Since \(z'\le N\), the numerical condition holds
in this case as well. Together with the full contraction ranks, this
completes the plane restriction argument whenever the two general
equations interpolate their plane section in the ranges at issue.

\section{Annihilators on the plane curve}
\label{surf:pre}

Suppose that $2a-2\le t<a+b-2$, where $a$ and $b$ are the two
smallest degrees. Fix the first form of degree $a$ and number the
remaining forms in order of nondecreasing degree. Write $y_i=t-d_i$
for their cofactor degrees. All generators under consideration have
degree less than $t$, so
\[
  1\le y_i\le a-3.
\]
Write $R$ for the four-variable hypersurface ring and $A$ for its
restriction to the general plane. Set $N(v)=\binom{v+2}{2}$ and
$N_4(v)=\binom{v+3}{3}$ for $v\ge0$, and give both functions
value zero for $v<0$. Then
\[
 B(v)=\dim R_v=N_4(v)-N_4(v-a),\qquad
 p(v)=\dim A_v=N(v)-N(v-a).
\]
In particular $p(y_i)=N(y_i)$. Each remaining generator has degree
at least $t-a+3\ge t/2+2$, so no pair contributes to the signed
coefficient at $t$ or in the two degrees of the lowered list.
Also
\[
 3N(a-3)<\tfrac12a(3a-1)\le p(t).
\]
Thus if the sum of the cofactor dimensions reaches $p(t)$, the longest
initial segment whose sum is strictly less than $p(t)$ has length
$m\ge3$. In the case of strict excess let $q=y_{m+1}$,
$z=p(t)-\sum_{i\le m}p(y_i)$ and
$z'=p(t-1)-\sum_{i\le m}p(y_i-1)$.

For the plane descent we first verify its numerical condition.
Put $V=B(t)-\sum_i B(y_i)$. When $V<z$, the identity
$B(y_i)=(y_i+3)N(y_i)/3$ gives
\begin{equation}\label{surf:volume}
 \sum_i N(y_i)>\frac{3(B(t)-z)}{a}\ge 2p(t)\ge p(t)+z'.
\end{equation}
For the middle inequality use $z\le N(q)\le N(a-3)$.
At $t=2a-2$ the difference
$3(B(t)-N(a-3))-2ap(t)$ equals
$(a^3-a^2+8a-6)/2$. Thereafter its derivative as a polynomial in
$t$ is $a(6t-7a+12)/2>0$. Equation~\eqref{surf:volume} gives
$r_2\ge V$ in the notation of Proposition~\ref{plane:deformation}. We next estimate
the ranks of the contractions that occur in that argument.

\begin{lemma}\label{surf:principal}
Let $X$ be the generic plane curve of degree $a$, with homogeneous
coordinate ring $A$. Let $g_1,\ldots,g_m$ be independently general
forms on $X$ whose cofactor degrees satisfy
$a-3\ge y_1\ge\cdots\ge y_m\ge q$, with $m\ge3$ and
$t\ge2a-2$. Suppose $\lambda\ne0$ is a functional on
$(A/(g_1,\ldots,g_m))_t$, defined over the rational coefficient
field or a purely transcendental extension. If
$\Ann_A(\lambda)_q\ne0$, there exist $1\le j\le q$
and $Y\in A_j\setminus\{0\}$ such that
\[
 \Ann_A(\lambda)_v=Y A_{v-j}
 \qquad(0\le v\le y_1).
\]
\end{lemma}

\begin{proof}
Take $j$ minimal and choose a nonzero $Y$ in the degree-$j$
annihilator over the coefficient field. Suppose there is an
annihilator outside $(Y)$ at some degree $v\le y_1$, and choose such a
section $D$ of least degree $e$. In particular $j\le e\le y_1$.

The common divisor of the zeros of $Y$ and $D$ on $X$, with their
common multiplicities, is defined over the coefficient field. Its
linear equivalence class is a multiple of the hyperplane class.
Indeed, the universal incidence of a point and a degree-$a$ plane
curve through it is a projective bundle over the plane. Its Picard
group is generated by the hyperplane classes from the plane and the
space of equations. The closure of a divisor on the generic curve
is Cartier on this smooth incidence variety. Restriction to the
generic curve kills the class from the space of equations. For an
additional purely transcendental extension, take the product of
the incidence variety with affine space and apply the same argument.
Consequently the common divisor is cut out by a section $G$ of
$\mathcal O_X(k)$ for some $k\ge0$. Sections here lift to homogeneous
polynomials by the restriction sequence of a plane hypersurface.
Since $D\notin(Y)$, we have $k<j$. Write
\[
  Y=GY',\qquad D=GD',\qquad j'=j-k,\quad e'=e-k,\quad t'=t-k .
\]
The sections $Y'$ and $D'$ have disjoint zero divisors. The nonzero
functional $\theta=G\lambda\in A_{t'}^*$ has no annihilator below
$j'$, and $Y'$ and $D'$ annihilate it. Each $g_i$ also annihilates
$\theta$, now with cofactor degree $y_i-k$.

The disjoint divisors show that $Y',D'$ form a homogeneous system
of parameters in the two-dimensional Cohen--Macaulay ring $A$,
hence a regular sequence. Its quotient $Q=A/(Y',D')$ is an
Artinian complete intersection of socle degree $a+j'+e'-3$. Put
\[
      w=a+j'+e'-3-t',\qquad w-j'=a+e-3-t<0.
\]
The functional $\theta$ factors through $Q_{t'}$, so $w\ge0$.
Since $w<j'\le e'$ and $\theta$ has no annihilator below $j'$, we
have $\dim Q_w=\dim A_w=h_w(\theta)$. Since $j'\le e'\le t'/2$,
ternary Gorenstein unimodality gives $h_w(\theta)\le h_{j'}(\theta)$
\cite{StanleySI,Zanello}.
By Lemma~\ref{lem:regular-incidence}, on each stratum of prescribed
ranks the projective family of such $\theta$ has dimension at most
\[
                  2h_{j'}(\theta)+h_{e'}(\theta)-1 .
\]

For fixed $[\theta]$ the independently general form $g_i$
imposes $h_{y_i-k}(\theta)$ linear conditions on its coefficients.
The degrees $y_i-k$ lie in the increasing half of the Hilbert
function of $\theta$, since $2y_i\le t$ and $k\ge0$. At least
three are at least $j'$, and the largest is at least $e'$.
These three forms impose at least $2h_{j'}(\theta)+h_{e'}(\theta)$
conditions. The resulting incidence cannot dominate their parameter
space. This contradicts the existence of $\theta$ over an extension
of the generic coefficient field and proves the assertion.
\end{proof}

\subsection*{The codimension estimate on the plane curve}

Put $c=p(t)=a(2t+3-a)/2$. Recall that $t\ge2a-2$, $1\le y_i\le a-3$,
and the retained forms satisfy
\begin{equation}\label{counts:crossing}
  m\ge3,\qquad
  \sum_{i=1}^m N(y_i)<c\le\sum_{i=1}^{m+1}N(y_i),\qquad q=y_{m+1}.
\end{equation}
Suppose the first annihilator occurs in degree $j\le q$.
Lemma~\ref{surf:principal} gives $h_j=N(j)-1$ and
$h_{y_i}=D_j(y_i):=N(y_i)-N(y_i-j)$.
The divisor of the regular element $Y$ has length $aj$ and its
coordinate ring has dimension $aj$ in degree $t\ge a+j-2$,
by the complete-intersection Hilbert series. Lemma~\ref{lem:regular-incidence}
applied to $Y$ thus bounds the dimension of this stratum, before the
retained equations are imposed, by $(N(j)-1)+aj-1$.
For $i\le m$, the rank $D_j(y_i)$ equals $j(2y_i+3-j)/2$. Each retained form imposes that many independent conditions on its own coefficients. A stratum which occurs for general retained forms must therefore satisfy
\begin{equation}\label{counts:dominance}
  \sum_{i=1}^{m}(2y_i+3-j)<2a+j+3.
\end{equation}
Indeed, dominance requires $\sum_{i=1}^m D_j(y_i)\le aj+N(j)-2$, and $aj+N(j)-1=j(2a+j+3)/2$.

\begin{lemma}\label{counts:numerical}
Suppose \eqref{counts:crossing} and \eqref{counts:dominance} hold for
$1\le j\le q$, and the signed coefficient in degree $t-1$ is positive.
Then
\begin{equation}\label{counts:budget}
 aj+N(j)-1+\sum_{i=1}^s N(y_i-j)\le c .
\end{equation}
\end{lemma}

\begin{proof}
Set $M=a-3$, $x=a-j$, $u=t-2a+2$, and $D_0=2t+3-a=3a-1+2u$.
Thus $x\ge3$, $u\ge0$ and $c=aD_0/2$. We first use the retained
forms to bound $x$. The ratio $(2y+3-j)/N(y)$ decreases for $y\ge j$,
as one sees by comparing consecutive terms. Since $j\le y_i\le M$
for $i\le m$ and $\sum_{i\le m}N(y_i)\ge c-N(M)$, we obtain
\[
 (a+x-3)\left(\frac{c}{N(M)}-1\right)
 \le \sum_{i\le m}(2y_i+3-j)<3a-x+3 .
\]
Consequently $(a+x-3)c<4aN(M)$. Using
$2N(M)=(a-2)(a-1)$ gives
\begin{equation}\label{counts:x}
 (x-1)D_0<(a-2)(a-3-2u).
\end{equation}
In particular $x<(a+1)/3$, since $D_0\ge3a-1$.

We next use positivity in degree $t-1$ to estimate the losses from
all the forms. Put $B=N_4(t-1)-N_4(t-a-1)$. No pair of the remaining
forms contributes in that degree, so $\sum_i N_4(y_i-1)<B$.
The identities for successive binomial coefficients give
\[
 2B=\sum_{v=t-a+1}^t v(v+1)
 \le t\sum_{v=t-a+1}^t(v+1)=tc .
\]
For $j\le y\le M$, the ratio
\[
 \frac{N(y-j)}{N_4(y-1)}
 =\frac{3(y-j+1)(y-j+2)}{y(y+1)(y+2)}
\]
is nondecreasing. Indeed, comparison at $y$ and $y+1$ reduces to
$y\le3(j-1)$, and $x<(a+1)/3$ gives this inequality throughout
the range. For $y<j$ the loss $N(y-j)$ is zero. Evaluating the
ratio at $M$ and using $2B\le tc$ and \eqref{counts:x}, we find
\[
\begin{aligned}
 2\sum_i N(y_i-j)
 &<\frac{6B(x-2)(x-1)}{(a-3)(a-2)(a-1)}\\
 &\le\frac{3a(x-2)}{2(a-1)}
           \frac{t(a-3-2u)}{a-3}
 \le 3a(x-2).
\end{aligned}
\]
The last inequality follows from
$t(a-3-2u)=2(a-1)(a-3)-uD_0$. Finally,
\[
 2\bigl(c-aj-N(j)+1\bigr)
 =2au+(4a+2-x)(x-1)+2>3a(x-2),
\]
since $x\le a$. This proves \eqref{counts:budget}.
\end{proof}

In either critical degree the preceding signed coefficient is positive. To see how \eqref{counts:budget} gives the required incidence bound, recall that the retained quotient has dimension $z=c-\sum_{i=1}^m N(y_i)$ in degree $t$. Over the general retained forms, the stratum with first annihilator degree $j\le q$ has dimension at most $aj+N(j)-2-\sum_{i=1}^{m}D_j(y_i)$. Its codimension in the projective dual of that quotient is therefore at least
\[
  c-aj-N(j)+1-\sum_{i=1}^{m}N(y_i-j)
  \ge\sum_{i=m+1}^s N(y_i-j).
\]
The last sum is exactly the total loss in contraction rank for the forms being deformed. When the functional has no annihilator through degree $q$, every one of these contractions has full rank. This completes the incidence estimate on the plane curve.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose the theorem fails and choose a counterexample of minimal total degree. By Proposition~\ref{crit:two} it has a discrepancy in degree $t=T-1$ or $T$. Lemma~\ref{crit:discard} and the reduction in Section~\ref{mid:section} leave either the point range \eqref{mid:point-range} or the range $t\ge 2d_1-2$, $2t\le S_4-4$. The point range has $t>d_3\ge d_1+d_2-1$ and is treated at the end of Section~\ref{points:section}. In the remaining range, Sections~\ref{points:section} and~\ref{surf:pre} apply according as $t\ge d_1+d_2-2$ or $t<d_1+d_2-2$. In both cases the plane deformation gives the predicted value, a contradiction.
\end{proof}

\begin{corollary}\label{crit:relations}
Let $A=S/(f_1,\ldots,f_r)$ and $M=H_1(f_1,\ldots,f_r;S)$ for a general tuple as in
Theorem~\ref{thm:main}. In every degree $v$ with $A_v\ne0$, all
relations among the $f_i$ are generated by the Koszul relations,
that is, $M_v=0$. For $r\ge4$, one has $\dim M_T=-F(T)$.
\end{corollary}
\begin{proof}
For $r<4$ the forms are a regular sequence. For $r\ge4$,
Theorem~\ref{thm:main} gives $E=T$ and $\dim A_v=F(v)$ for $v<T$.
The Euler identity in the proof of Proposition~\ref{crit:two} then
gives $M_v=0$ for $v<T$ and $\dim M_T=-F(T)$.
\end{proof}

\appendix

\section{Multiplication in the initial range}\label{sec:initial}

The incidence argument follows the approach of Hochster and Laksov
\cite{HL}, developed further by Aubry~\cite{Aubry} and by Boij,
Dannetun and Lundqvist~\cite[\S2]{BDL}. In four variables the
parity classes of the monomials give a bound on each rank stratum
which applies to different generating degrees simultaneously.

\begin{proposition}\label{prop:initial}
Let $S$ be the polynomial ring in four variables and let
$f_1,\ldots,f_r$ be general forms of degrees $d_i\ge a$. For
$0\le t\le 2a-3$, the map
$\bigoplus_i S_{t-d_i}\to S_t$, $(g_i)\mapsto\sum_i g_i f_i$,
has maximal rank.
\end{proposition}
\begin{proof}
Work over an algebraic closure and write $n_v=\dim S_v$.
For $0\ne\lambda\in S_t^*$, multiplication defines a pairing
$S_q\times S_{t-q}\to k$, $(u,v)\mapsto\lambda(uv)$.
When $q>0$ and $t\ge 2q+3$, the projective locus of functionals
for which this pairing has rank $h$ has dimension at most
\begin{equation}\label{eq:initial-strata}
                         n_t h/n_q-1.
\end{equation}
To see this, let $U\subset S_q$ and $V\subset S_{t-q}$ be its
two kernels at a point of the rank stratum. On the affine cone,
every tangent vector $\mu$ to this stratum annihilates $UV$.
Indeed, in bases adapted to the two kernels the matrix at
$\lambda$ consists of an invertible $h\times h$ block and zero
elsewhere. Differentiating the $(h+1)$-minors containing this
block gives $\mu(uv)=0$ for each $u\in U$, $v\in V$.
It suffices, therefore, to bound $\dim(S_t/UV)$.

Fix a monomial order and let $J$ be the ideal generated by the
leading monomials of $U$. In degree $q$ its quotient has dimension
$h$. Write each degree-$t$ exponent as $\alpha=2\gamma+\varepsilon$,
where $\varepsilon\in\{0,1\}^4$. If $x^\gamma\in J$, there is some
$u\in U$ with leading exponent $\beta\le\gamma$ coordinatewise.
The element $x^{\alpha-2\beta}u$ belongs to $V$ since $u$
annihilates $\lambda$ in degree $q$. Thus $x^{\alpha-2\beta}u^2$
belongs to $UV$ and has leading exponent $\alpha$.
For each admissible $\varepsilon$, the half-degree
$v=(t-|\varepsilon|)/2$ is at least $q$. At the boundary $t=2q+3$
this follows because $|\varepsilon|$ is odd and hence at most three.
By Boij and Smith~\cite[Theorem~2.1]{BS}, the ratios
$\dim(S/J)_v/n_v$ are nonincreasing. Hence at most the fraction
$h/n_q$ of the degree-$v$ monomials lie outside $J$. Summing over the parity
classes bounds $\dim(S_t/UV)$ by $n_t h/n_q$, proving
\eqref{eq:initial-strata}. For $q=0$ the same bound holds because
the pairing has rank one.

Discard indices with $q_i=t-d_i<0$. If none remain, the assertion
is immediate. For every other index $t\ge 2q_i+3$ whenever $q_i>0$.
Set $b_i=n_{q_i}$ and adjoin
$p=\max\{0,n_t-\sum_i b_i\}$ general forms of degree $t$.
On a joint rank stratum let $h_i$ be the rank of the $i$th pairing
and $u=\min_i h_i/b_i$. Its projective dimension is at most
$n_tu-1$. For a fixed $[\lambda]$ on the stratum, annihilating
the image imposes $h_i$ independent linear conditions on $f_i$
and one on each adjoined form. The parameters are independent,
and the total number of conditions is
$\sum_i h_i+p\ge u\sum_i b_i+p\ge un_t$.
The incidence therefore has dimension strictly below the parameter
space. There are finitely many rank strata, so the enlarged
multiplication map is generically surjective. Removing the $p$
adjoined forms leaves cokernel dimension at most $p$, which is
also the lower bound given by the dimensions of source and target.
\end{proof}

\end{document}